\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,textwidth=146mm,textheight=235mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{teal}{HTML}{124F57}
\definecolor{ochre}{HTML}{90451F}
\hypersetup{bookmarksnumbered=true,colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal,
pdftitle={Verifying Ideal Sets in Autoepistemic Argumentation},
pdfauthor={Yutong Zhang and Yaoran Yang}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\As}{\mathcal A}
\newcommand{\Fm}{\mathcal L}
\newcommand{\Mod}{\mathcal M}
\newcommand{\Adm}{\operatorname{Adm}}
\newcommand{\Pref}{\operatorname{Pref}}
\newcommand{\Ideal}{\operatorname{Ideal}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\ent}{\models_T}
\newcommand{\nent}{\not\models_T}
\newcommand{\atk}{\mathrel{\triangleright}}
\newcommand{\Piv}{\Pi^{\mathrm p}_4}
\newcommand{\Piii}{\Pi^{\mathrm p}_3}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\cnt}{\#\!\cdot\!\Piii}
\newcommand{\Vfy}{\mathsf{VerifyIdeal}}
\newcommand{\CA}{\mathsf{CredIdeal}}
\newcommand{\Good}{\operatorname{Good}}
\newcommand{\Bad}{\operatorname{Bad}}
\newcommand{\sgnset}[2]{[#1]_{#2}}
\newcommand{\pr}{\mathord{\upharpoonright}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\title[Verifying ideal sets]{Verifying Ideal Sets in Autoepistemic Argumentation}
\author[Y. Zhang]{Yutong Zhang}
\author[Y. Yang]{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{}

\begin{document}
\begin{abstract}
An ideal set in autoepistemic argumentation is an admissible set of assumptions contained in every preferred extension. We prove that verifying ideal sets is $\Piv$-complete, settling a conjecture of Dunne. Hardness holds for consistent 3-CNF theories in which belief applies only to ordinary atoms, even when the query is an admissible singleton. For 2-CNF theories with the same restriction on belief, verification is $\coNP$-complete. Our reduction maps each refuting outer assignment of a four-block quantified Boolean formula to exactly one preferred extension omitting the query. A bijection between preferred extensions and their finite restrictions makes the correspondence exact even for the full language with nested beliefs. Credulous reasoning over ideal sets is $\Piv$-complete. Counting preferred extensions that omit a specified assumption is $\cnt$-complete under parsimonious reductions.
\end{abstract}
\maketitle

\section{The original conjecture}
In autoepistemic logic (AEL), every preferred extension may entail a sentence $\theta$ even when the singleton assumption set $\{B\theta\}$ cannot defend itself. Verifying an ideal set requires checking both its admissibility and its inclusion in every preferred extension.

Dunne \cite[pp.~1580, 1589]{dunne} proved the $\Piv$ upper bound in Corollary~9 and conjectured the matching lower bound in Section~5. Following Definition~5 and Table~6 of that paper, we write
\begin{equation}\label{eq:target}
 (T,\Delta)\in\Vfy
 \ \Longleftrightarrow\
 \Delta\in\Adm(T)\ \land\
 (\forall H\in\Pref(T))\ \Delta\subseteq H.
\end{equation}
The input consists of a finite propositional AEL theory $T$ and a finite set $\Delta$ of assumptions given as a list. Here $\Adm(T)$ is the family of admissible sets over the full language and $\Pref(T)$ consists of its inclusion-maximal members. Only the sets $H$ in the universal quantifier must be maximal.

\begin{theorem}\label{th:main}
$\Vfy$ is $\Piv$-complete under polynomial-time many-one reductions. Hardness holds for consistent 3-CNF theories in which each modal atom has the form $Ba$ with $a$ an ordinary atom. The reduction always produces an admissible singleton $\Delta=\{Bu\}$ for a designated ordinary atom $u$.
\end{theorem}

\lead{Sceptical consequence.}
Dimopoulos, Nebel and Toni \cite[Theorem 21]{dnt} proved fourth-level hardness for sceptical consequence under preferred semantics. Their query $F=\bigwedge_j t_j$ records whether the variables in the second block have been assigned. For \eqref{eq:target} the queried assumptions must themselves be admissible. Our construction uses two individually admissible singletons. Their union forces a negative assumption whose defense tests the final $\forall Z\,\exists W$ block pair.

Dunne's conference paper \cite{comma} treats abstract argumentation. The journal paper \cite[\S4]{dunne} extends the analysis to assumption-based frameworks. Its Lemma~4 uses flatness to combine closed sets. In AEL even the union of two closed admissible singletons may force a third assumption. Recent work on non-flat argumentation \cite[\S\S2--3]{nonflat} studies rule-based instantiations. In AEL, classical consequence determines closure over infinitely many signed beliefs. To count preferred extensions exactly we show that each preferred restriction to the input vocabulary has a unique full extension (Theorem~\ref{th:bij}).

\section{Semantics and finite representation}\label{sec:proj}
Let $\Fm$ be the countable propositional language with Boolean connectives and the unary operator $B$. Ordinary classical consequence treats syntactically different modal atoms $B\alpha$ as distinct propositional variables. Assigning a truth value to $B\alpha$ does not assign a value to $\alpha$. The assumptions and their contraries are given by \cite[\S4.2.3]{dunne}
\begin{equation}\label{eq:contrary}
 \As=\{B\alpha,\neg B\alpha:\alpha\in\Fm\},\qquad
 \overline{B\alpha}=\neg B\alpha,\qquad
 \overline{\neg B\alpha}=\alpha .
\end{equation}
For $S,D\subseteq\As$, call $S$ consistent if $T\cup S$ has a model. Write $S\ent\theta$ if $T\cup S$ classically entails $\theta$. We say that $S$ attacks $D$, written $S\atk D$, if $S\ent\overline a$ for some $a\in D$. A set is closed when $S=\{a\in\As:S\ent a\}$, and conflict-free when $S\not\atk S$. It is admissible if it is closed, conflict-free and
\[
     D\atk S\quad\Longrightarrow\quad S\atk D
     \qquad\text{for every closed }D\subseteq\As .
\]
Attacking sets need not be conflict-free. Preferred extensions are inclusion-maximal admissible sets. Put $\Ideal(T)=\{S\in\Adm(T):\forall H\in\Pref(T),\ S\subseteq H\}$.

If $T$ is inconsistent, its only closed set is $\As$, which attacks itself. There are no admissible sets. Henceforth assume $T$ consistent. Every admissible set is consistent with $T$ by the same observation. An inconsistent closed attacker is $\As$ and is counterattacked by every set, since $\neg B\top\in\As$ has the tautological contrary $\top$ (write $\top$ for any fixed tautology).

\lead{Finite vocabulary.}
For a formula or finite family $E$, let $\Mod(E)$ be the set of all modal atoms occurring in $E$, including nested occurrences. Let $C$ be a finite set of modal atoms containing $\Mod(T)$, with $\Mod(\alpha)\subseteq C$ whenever $B\alpha\in C$. Put
\[
 \As_C=\{a,\neg a:a\in C\}, \qquad
 S\pr C=S\cap\As_C,\qquad
 \cl_C(S)=\{l\in\As_C:S\ent l\}.
\]
On $C$ we require consistency, closure in $\As_C$, conflict-freedom, and defense against every \emph{consistent} closed subset of $\As_C$. Write $\Adm_C$ and $\Pref_C$ for the resulting admissible and maximal admissible sets. The restriction to consistent attackers is justified by the automatic counterattack against $\As$ above.

\begin{lemma}\label{lem:ind}
For every consistent $H\subseteq\As$ and every sentence $\theta$ with $\Mod(\theta)\subseteq C$,
\[
       H\ent\theta\quad\Longleftrightarrow\quad H\pr C\ent\theta.
\]
The projection of a consistent closed set is closed on $C$. Every consistent set closed on $C$, viewed as a subset of $\As$, is already closed.
\end{lemma}
\begin{proof}
Given a model of $T\cup(H\pr C)$ falsifying $\theta$, keep its ordinary atoms and the values on $C$. Assign each outside modal atom to respect its sign in $H$. Consistency excludes opposite signs, and the new values affect neither $T$ nor $\theta$. The converse follows by monotonicity. Apply this equivalence to each signed atom on $C$ to obtain closure under projection. Conversely, a consistent premise set on $C$ forces neither sign of any outside modal atom, since either truth value can be chosen independently.
\end{proof}

\begin{lemma}\label{lem:lift}
If $H\in\Adm(T)$, then $H\pr C\in\Adm_C$. Each $S\in\Adm_C$ belongs to $\Adm(T)$. Moreover, if $H\in\Adm(T)$, $S\in\Adm_C$ and $H\pr C\subseteq S$, then $H\cup S\in\Adm(T)$.
\end{lemma}
\begin{proof}
An attack by a consistent closed set on $C$ against $H\pr C$ is a full closed attack against $H$. The counterattack projects by Lemma~\ref{lem:ind} since every modal atom in the contrary of an assumption in $\As_C$ belongs to $C$. This proves projection, with closure and conflict-freedom immediate. Conversely, for $S\in\Adm_C$ every consistent closed attack against $S$ projects to a closed attack on $C$. A counterattack against that projection suffices. Lemma~\ref{lem:ind} gives full closure.

For the last assertion put $K=H\cup S$. Consistency follows by combining a model of $T\cup S$ with the outside signs of $H$. We have $K\pr C=S$. By Lemma~\ref{lem:ind}, every sign in $\As_C$ forced by $K$ belongs to $S$. An outside atom unsigned in $H$ remains free in $K$, so $K$ is closed. Both constituents defend their members against every full closed attack, and these defenses persist in $K$. If $K$ attacks $S$, projection gives $S\atk S$. If $K$ attacks $H$, then $H\atk K$ by defense. This gives either $H\atk H$ or $H\atk S$, the latter again implying $S\atk S$ by projection and monotonicity. All cases contradict conflict-freedom.
\end{proof}

\begin{theorem}\label{th:bij}
Restriction to $C$ gives a bijection
\[
                \Pref(T)\longrightarrow\Pref_C .
\]
For $S\subseteq\As_C$, $S$ is ideal in the full language if and only if $S\in\Adm_C$ and $S$ is contained in every member of $\Pref_C$. The restriction of any full ideal set is ideal on $C$.
\end{theorem}
\begin{proof}
Let $H\in\Pref(T)$. If $H\pr C$ had a proper admissible enlargement $S$ on $C$, then $H\cup S$ would be a proper admissible enlargement of $H$ by Lemma~\ref{lem:lift}. Thus $H\pr C\in\Pref_C$.

Fix $H_0\in\Adm(T)$ and order its admissible supersets by inclusion. The empty chain is bounded by $H_0$. For a nonempty chain let $K$ be its union. By propositional compactness, inconsistency, an entailed sign outside $K$, or an attack on a member of $K$ by $K$ would have a finite witness. One set in the chain would contain all premises of that witness and, in the last case, also the attacked member. This contradicts admissibility. If a closed set attacks $K$, its target belongs to a member of the chain that already counters the attack. Thus $K$ is an admissible upper bound. Zorn's lemma gives a preferred extension containing $H_0$.

For $S\in\Pref_C$, take $H_0=S$ using Lemma~\ref{lem:lift}. Any full preferred extension containing $S$ restricts to an admissible superset of $S$ on $C$, hence to $S$ itself. This proves surjectivity.

For uniqueness add a single atom $a=B\theta\notin C$ with $\Mod(\theta)\subseteq C$. Two full preferred sets agreeing on $S$ over $C$ project to preferred sets on $C'=C\cup\{a\}$. The only candidates over $S$ are $S$, $S\cup\{a\}$ and $S\cup\{\neg a\}$. A positive extension would have to counter the closed attacker
\[
       \cl_{C'}(\{\neg a\})=\cl_C(\varnothing)\cup\{\neg a\}.
\]
This attacker is consistent because $a$ is independent of $T$. The positive extension cannot attack $\cl_C(\varnothing)\subseteq S$ without attacking itself. It must therefore entail $\theta$, equivalently $S\ent\theta$ by Lemma~\ref{lem:ind}. A negative extension requires $S\nent\theta$ by conflict-freedom. Hence at most one signed extension can be admissible. If either is admissible the unsigned candidate is not maximal. Thus the two projections agree on $C'$. Adding the missing modal subformulas of any given formula in order from innermost to outermost proves equality on the entire language. The ideality statements now follow from Lemma~\ref{lem:lift}, surjectivity and inclusion.
\end{proof}

\lead{A sceptical consequence without singleton defense.}
Let $T=\{u\}$ with $u$ ordinary, and $p=Bu$. On $\{p\}$ the only preferred restriction is $\{p\}$, since $\neg p$ attacks itself and $\{p\}$ defends itself via $u$. Hence every full preferred extension entails $p$. The closed set $\{\neg Bp\}$ attacks $\{Bp\}$, and its only member has contrary $p$. Since $T\cup\{Bp\}$ does not entail $p$, the singleton is inadmissible.

\begin{prop}\label{prop:upper}
$\Vfy\in\Piv$.
\end{prop}
\begin{proof}
Take $C=\Mod(T\cup\Delta)$. Signed sets have polynomial descriptions. A SAT oracle decides consistency, all closure tests and attacks, by polynomially many calls. Nonadmissibility can be witnessed by a failed preliminary test or a guessed consistent closed attacker without a counterattack. This is a $\Sigma^{\mathrm p}_2$ test for nonadmissibility, so deciding membership in $\Adm_C$ is in $\Pi^{\mathrm p}_2$. A proper admissible enlargement can be guessed and checked in $\Sigma^{\mathrm p}_3$, so $\Pref_C$ is in $\Piii$. By Theorem~\ref{th:bij} a negative answer is witnessed by nonadmissibility or a preferred set on $C$ missing a query literal. This is in $\Sigma^{\mathrm p}_4$.
\end{proof}

\section{Encoding a four-block formula}\label{sec:encode}
We reduce from truth of quantified Boolean formulas of the form
\begin{equation}\label{eq:qbf}
 \Psi=\forall X\,\exists Y\,\forall Z\,\exists W\ \Phi(X,Y,Z,W),
\end{equation}
where $\Phi$ is a conjunction of clauses of width at most three. This problem is $\Piv$-complete. By the bounded-quantifier characterization of $\Piv$, it suffices to encode a polynomial-time predicate on four bit strings. Unroll a deterministic single-tape computation into a polynomial-size circuit, encoding the state at the head position. Each cell update reads a constant-size neighborhood. Fix constants by unit clauses. For each AND gate $t=r\land s$ use $(\neg t\lor r),(\neg t\lor s),(t\lor\neg r\lor\neg s)$, and for $t=\neg r$ use $(t\lor r),(\neg t\lor\neg r)$. Force the output true and include the gate variables in the final existential block. Evaluation extends a true input, and the clauses force correct gate values in the converse direction. Direct quantification gives membership.

For total assignments $\xi,\eta$ to $X,Y$ define
\[
 \Good(\xi,\eta)\ \Longleftrightarrow\ 
       \forall Z\,\exists W\ \Phi(\xi,\eta,Z,W),\qquad
 \Bad(\xi)\ \Longleftrightarrow\ \forall\eta\ \neg\Good(\xi,\eta).
\]
Each $\xi$ satisfying $\Bad$ will index exactly one preferred extension omitting the query, regardless of the number of inner witnesses.

\subsection{The theory}
Use fresh ordinary atoms $u,v,h$, and ordinary atoms $r_i,s_j,t_k$ indexed by the three outer blocks, adding $t_0$ for one extra bit. The modal atoms are
\[
 p=Bu,\quad d=Bv,\quad b=Bh,\qquad
 x_i=Br_i,\quad y_j=Bs_j,\quad z_k=Bt_k\quad (0\le k\le |Z|).
\]
Indices for $x,y$ start at one. The letters $W$ denote ordinary propositional atoms. In $\Phi(x,y,z,W)$ the original $Z$ variables use indices starting at one. Let $T_\Psi$ consist of the following formulas, with indexed lines repeated for all indicated atoms.
\begin{align}
 &u,\quad v,\quad \neg p\lor\neg d\lor\neg b ,\label{eq:joint}\\
 &x_i\leftrightarrow r_i ,\label{eq:x}\\
 &y_j\lor p,\quad \neg p\lor\neg y_j\lor s_j ,\label{eq:y}\\
 &z_k\lor t_k\qquad(0\le k\le |Z|),\label{eq:z}\\
 &h\lor\neg z_0\lor \Phi(x,y,z,W).\label{eq:matrix}
\end{align}
The query is $\Delta=\{p\}$. Write the equivalences as pairs of binary clauses. Distribute the first two literals of \eqref{eq:matrix} over the clauses of $\Phi$. Split any long clause $l_1\lor l_2\lor D$ into
\[
       (l_1\lor l_2\lor e)\ \land\ (\neg e\lor D)
\]
with a fresh ordinary atom $e$, repeating as needed. For each assignment to the old vocabulary a value for $e$ exists exactly when the old clause is satisfied. For $C=\Mod(T_\Psi)$, no splitting atom occurs in a contrary of a member of $\As_C$. Projecting away these ordinary atoms preserves every closure and attack test on $C$. The resulting 3-CNF has linearly many literal occurrences. Numbering fresh atoms in binary costs $O(n\log(n+2))$ bits in total for input length $n$.

\begin{lemma}\label{lem:models}
Write $C=\Mod(T_\Psi)$. A total assignment to $C$ extends to a model exactly when
\begin{equation}\label{eq:project}
      \neg(p\land d\land b)\quad\text{and}\quad
      \bigwedge_j(p\lor y_j)
\end{equation}
hold. Subject to these constraints the $r_i$ equal the $x_i$, an $s_j$ is forced true precisely by $p\land y_j$, and a $t_k$ precisely by $\neg z_k$. With these modal values, $h$ can be false exactly when $z_0$ is false or some assignment to $W$ makes $\Phi$ true.
\end{lemma}
\begin{proof}
The displayed constraints are necessary. To extend any assignment satisfying them, set $u,v$ true, copy $x_i$ to $r_i$, and choose the indicated values of $s_j,t_k$, setting all unforced ones false if desired. Taking $h$ true always satisfies the last line. With $h$ false that line gives exactly the stated condition. Choose the splitting variables last. In particular $b$ and $h$ can have different truth values.
\end{proof}

For a partial assignment $\xi$, let $\sgnset{\xi}{x}$ contain $x_i$ for each specified one and $\neg x_i$ for each specified zero. Use the same notation for the other blocks. All subsequent arguments through Section~\ref{sec:derive} take place over $C$ using the finite semantics of Section~\ref{sec:proj}.

\begin{lemma}\label{lem:query}
The sets $\{p\}$, $\{d\}$ and
\[
                   D_\xi=\{d\}\cup\sgnset{\xi}{x}
\]
are closed and admissible for every partial $\xi$.
\end{lemma}
\begin{proof}
By \eqref{eq:project}, each unspecified modal bit can separately take either value when $p$ alone is fixed true, or when $d$ is fixed true together with the specified $x$ signs. For example to make $b$ true in the latter case set $p$ false and all $y$ bits true. Thus the sets are consistent and closed. They are conflict-free by \eqref{eq:contrary} and \eqref{eq:x}. A closed attacker of $p$ or $d$ contains its negative sign and is countered by the fact $u$ or $v$. An attack on a signed $x_i$ requires the opposite sign by \eqref{eq:x} and closure, and the chosen sign counters it.
\end{proof}

By \eqref{eq:joint}, the union $\{p,d\}$ forces $\neg b$. Every admissible superset of the union must therefore counter each closed set that entails $h$.

\section{Classification of the preferred extensions}\label{sec:class}
\begin{lemma}\label{lem:exclude}
No admissible set contains $\neg p,\neg d$, either sign of any $z_k$, or $b$. If it omits $p$ it contains no signed $y_j$.
\end{lemma}
\begin{proof}
The two negative signs $\neg p,\neg d$ attack themselves via $u,v$. A negative $\neg z_k$ attacks itself by \eqref{eq:z}. A positive $z_k$ is attacked by the consistent closed singleton $\{\neg z_k\}$. To counter it would require $t_k$. With $z_k$ true one can set $t_k$ false in any model of the candidate, leaving the modal values unchanged. This applies also to $z_0$.

The singleton $\{\neg b\}$ is closed by \eqref{eq:project} and attacks $b$. A counterattack needs $h$. Because no $z$ sign is present, a model of the candidate can be changed to $z_0$ false, $t_0$ true and $h$ false, with splitting atoms recomputed. Thus $b$ cannot be defended.

Finally $\neg y_j$ forces $p$. The positive $y_j$ is attacked by the closure of $\{\neg y_j\}$, which by \eqref{eq:project} is precisely $\{\neg y_j,p\}$. A counterattack needs $\neg p$ or $s_j$. The former is excluded by closure and conflict-freedom. If $p$ is absent from a closed set, there is a model with $p$ false, where $s_j$ can be made false as well.
\end{proof}

\subsection{Defending the forced assumption}
For total $\xi,\eta$ put
\[
 U_{\xi\eta}=\{p\}\cup\sgnset{\xi}{x}\cup\sgnset{\eta}{y},
 \qquad V_{\xi\eta}=U_{\xi\eta}\cup\{d,\neg b\}.
\]
A pair of total assignments is compatible with a set if it respects all its specified $x,y$ signs.

\begin{lemma}\label{lem:obstruction}
If $S$ is admissible and $\neg b\in S$, then $\Good(\xi,\eta)$ holds for every pair compatible with $S$.
\end{lemma}
\begin{proof}
Otherwise choose such a pair and $\zeta$ with $\Phi(\xi,\eta,\zeta,W)$ false for every $W$. Consider
\[
 A=\cl_C\bigl(\sgnset{\xi}{x}\cup\sgnset{\eta}{y}\cup
             \sgnset{\zeta}{z}\cup\{z_0\}\bigr).
\]
This set is consistent by Lemma~\ref{lem:models}. Its only possible additional sign is $p$, forced exactly when there is a negative $y$ sign. If all specified $y$ signs are positive (also if $Y$ is empty), either value of $p$ works with $d=b=0$. In every case, $d$ and $b$ can each be varied with the other false. Every model of $T_\Psi\cup A$ satisfies $h$, so $A$ attacks $\neg b$.

We check $S\nent\overline l$ separately for each $l\in A$. For an $x_i$ sign the contrary is equivalent under $T_\Psi$ to the opposite sign, by $x_i\leftrightarrow r_i$. Compatibility and closure rule this out, and also rule out $\neg y_j$ when $y_j\in A$. For $\neg y_j\in A$, extend $S$ with $p=d=1$, $b=0$ and the values $\xi,\eta$. This is possible by Lemmas~\ref{lem:models} and~\ref{lem:exclude}. Since $y_j=0$, we may set $s_j=0$ and $h=1$.

For $z_k\in A$ (including $z_0$), closure and Lemma~\ref{lem:exclude} give $S\nent\neg z_k$. For $\neg z_k\in A$, choose $z_k=h=1$ and $t_k=0$ in a model of $S$. Finally $S\nent\neg p$, so $S$ cannot attack an added $p$ either. Thus $A$ is a closed attacker of $S$ with no counterattack, contradicting admissibility. This argument allows $A$ to attack itself.
\end{proof}

\begin{lemma}\label{lem:extension}
$U_{\xi\eta}$ is always admissible, and $V_{\xi\eta}$ is admissible exactly when $\Good(\xi,\eta)$ holds.
\end{lemma}
\begin{proof}
Both sets are consistent and closed by \eqref{eq:project}. In $U_{\xi\eta}$ each of $d,b$ can vary with the other false. In both sets the $z$ bits are unrestricted. Neither set attacks itself. In particular a selected negative $y_j$ permits $s_j$ false, and $z_0$ false permits $h$ false.

Defense of $p,d$ and the $x$ signs is as in Lemma~\ref{lem:query}. A closed attacker of a positive $y_j$ contains $\neg y_j$, countered by $s_j$ since $p,y_j$ are selected. An attacker of a negative $y_j$ must entail $s_j$. By Lemma~\ref{lem:models}, a consistent attacker using only signed assumptions can do so only if it forces both $p$ and $y_j$. Closure then places $y_j$ in it and the selected $\neg y_j$ counters it. This proves admissibility of $U_{\xi\eta}$.

For $V_{\xi\eta}$ necessity follows from Lemma~\ref{lem:obstruction}. Suppose $\Good(\xi,\eta)$ holds. Take a consistent closed $A$ not counterattacked by $V_{\xi\eta}$. It contains none of $\neg p,\neg d,b$, since their contraries are consequences of $V_{\xi\eta}$. All its $x,y$ signs agree with $\xi,\eta$ since each selected sign counters the opposite sign. Thus we can set $p,d$ true, $b$ false, use $\xi,\eta$ and extend the $z$ signs of $A$ arbitrarily to total values. For those values choose $W$ satisfying $\Phi$ by goodness. Lemma~\ref{lem:models} supplies a model of $T_\Psi\cup A$ with $h$ false. Hence $A$ cannot attack $\neg b$, as required.
\end{proof}

\begin{theorem}\label{th:class}
For $C=\Mod(T_\Psi)$ the entire family of preferred restrictions is the disjoint union
\begin{equation}\label{eq:class}
 \Pref_C=
 \{V_{\xi\eta}:\Good(\xi,\eta)\}
 \ \dot\cup\ \{U_{\xi\eta}:\neg\Good(\xi,\eta)\}
 \ \dot\cup\ \{D_\xi:\Bad(\xi)\},
\end{equation}
where all indices range over total assignments.
\end{theorem}
\begin{proof}
Let $S$ be admissible. If $\neg b\in S$, complete its $x,y$ signs in any way. Lemmas~\ref{lem:exclude}--\ref{lem:extension} place $S$ inside the corresponding admissible $V_{\xi\eta}$. If $\neg b\notin S$ and $p\in S$, then $d\notin S$ by \eqref{eq:joint} and closure. Thus $S$ lies inside an admissible $U_{\xi\eta}$. If both $\neg b$ and $p$ are absent, $S$ lies inside $D_\xi$ for any completion of its $x$ signs.

Now fix total assignments $\xi,\eta$. Each admissible $V_{\xi\eta}$ is maximal by Lemma~\ref{lem:exclude} and consistency. A strict admissible enlargement of $U_{\xi\eta}$ would have to contain $\neg b$, either directly or because adding $d$ forces it. This is possible exactly for a good pair. Finally a strict admissible enlargement of $D_\xi$ must contain $\neg b$, since introducing any $y$ sign requires $p$ and adding $p$ forces $\neg b$. Such an enlargement exists precisely when some $\eta$ is good for $\xi$, by Lemmas~\ref{lem:obstruction} and~\ref{lem:extension}. The $x,y$ signs distinguish the indices within each family, and membership of $p$ and $d$ distinguishes the three families in \eqref{eq:class}. Figure~\ref{fig:class} shows the two cases for $D_\xi$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small, every node/.style={inner sep=3pt},
pt/.style={draw=teal,fill=teal!5,rounded corners=2pt,minimum width=17mm,minimum height=7.5mm},
miss/.style={pt,draw=ochre,fill=ochre!5},edge/.style={->,>=stealth,thick,teal}]
\node[teal] at (-3.5,2.55) {\bfseries Some $\eta$ is good};
\node[pt] (v) at (-3.5,1.56) {$V_{\xi\eta}$};
\node[pt] (u) at (-5,0.2) {$U_{\xi\eta}$};
\node[miss] (d) at (-2,0.2) {$D_\xi$};
\draw[edge] (u) -- (v);
\draw[edge] (d) -- (v);
\draw[black!22] (0,-0.28)--(0,2.85);
\node[ochre] at (3.5,2.55) {\bfseries No $\eta$ is good};
\node[pt] at (2.05,1.56) {$U_{\xi\eta}$};
\node[miss] at (4.95,1.56) {$D_\xi$};
\node[align=center] at (2.05,0.38) {One per $\eta$\\contains $p$};
\node[align=center] at (4.95,0.38) {One per such $\xi$\\omits $p$};
\end{tikzpicture}
\caption{For fixed $\xi$, the left panel shows one $\eta$ with $\Good(\xi,\eta)$. Any other $\eta$ failing this test still gives a maximal $U_{\xi\eta}$. If all choices fail, $D_\xi$ is maximal as well. Arrows denote strict inclusion on $C$.}
\label{fig:class}
\end{figure}

\section{Proof of the verification bound}\label{sec:derive}
\begin{proof}[Proof of Theorem~\ref{th:main}]
The input $\Delta=\{p\}$ is admissible by Lemmas~\ref{lem:query} and~\ref{lem:lift}. By Theorem~\ref{th:bij} and \eqref{eq:class},
\begin{align*}
 (T_\Psi,\{p\})\in\Vfy
 &\ \Longleftrightarrow\ \text{every member of $\Pref_C$ contains $p$}\\
 &\ \Longleftrightarrow\ \nexists\,\xi\ \Bad(\xi)\\
 &\ \Longleftrightarrow\ \forall\xi\,\exists\eta\,\forall\zeta\,\exists w\
                  \Phi(\xi,\eta,\zeta,w)
 \ \Longleftrightarrow\ \Psi\text{ is true}.
\end{align*}
All variables, including unused quantified bits, receive their indexed clauses, except that unused $W$ bits can be discarded. Empty blocks have one empty assignment. The extra $z_0$ is present even for empty $Z$. An empty conjunction adds no matrix clauses and an empty clause yields $h\lor\neg z_0$. This polynomial-time many-one reduction proves the conjectured lower bound already on the stated subclass. Proposition~\ref{prop:upper} gives membership for arbitrary inputs.
\end{proof}

\lead{Two examples.}
Take one bit each in $X,Y$ and no inner bits. For $\Phi=(x\lor y)\land(x\lor\neg y)$ there are two $V$ sets for $x=1$, two $U$ sets for $x=0$, and one $D_0$. The latter refutes ideality even though no admissible set attacks $p$, since such an attacker would contain $\neg p$. This exhibits the failure of the flat-framework criterion. For $\Phi=(x\leftrightarrow y)$ each $x$ has a good choice. The four pairs yield two $U$ and two $V$ sets, with no maximal $D$ set. The query is ideal even though half the pairs fail.

\section{The boundary at two literals}\label{sec:krom}
Restrict $T$ to Krom form, a conjunction of clauses with at most two literals. All beliefs in the input, including the query, must be of the form $Ba$ for an ordinary atom $a$, with either sign allowed. The semantic universe remains unchanged. Work on $C=\Mod(T\cup\Delta)$.

\begin{lemma}\label{lem:unary}
If $T$ is consistent, every inclusion-minimal set of literals inconsistent with $T$ has at most two elements. For any set $S$ of literals, if $T\cup S$ is consistent and entails a literal $l$, then $T$ alone or $T$ with one member of $S$ entails $l$.
\end{lemma}
\begin{proof}
The coordinatewise majority of three models satisfies every binary clause. Otherwise each of the two literals would be false in at least two models, so both would be false in one. The same holds for units. If a minimal inconsistent set had three distinct literals, choose three models of $T$, each satisfying all the requirements except one of these three, with different exceptions. Their majority meets all requirements. For the second claim, compactness gives a finite subset of $S\cup\{\neg l\}$ inconsistent with $T$. A minimal such subset contains $\neg l$ because $T\cup S$ is consistent, and it contains at most one other literal.
\end{proof}

\begin{lemma}\label{lem:krom}
For these inputs admissibility on $C$ is decidable in polynomial time, and
\begin{equation}\label{eq:krom}
 \Delta\in\Ideal(T)\quad\Longleftrightarrow\quad
 \Delta\in\Adm_C\ \land\ \nexists A\in\Adm_C\ (A\atk\Delta).
\end{equation}
\end{lemma}
\begin{proof}
If $T$ is inconsistent, both sides of \eqref{eq:krom} are false. Test consistency and literal consequence by 2-SAT, adding unit clauses as needed. An empty clause makes the instance unsatisfiable. Otherwise represent each unit $l$ by $l\lor l$ and each clause $l\lor m$ by the implications $\neg l\to m$ and $\neg m\to l$. A complementary pair in one strongly connected component makes satisfaction impossible. Otherwise take a topological order of the components and set the later of each complementary pair true. Indeed, a violated implication $l\to m$ would give $\rho(\neg l)<\rho(l)\le\rho(m)<\rho(\neg m)\le\rho(\neg l)$ for the component ranks $\rho$, using also the contrapositive edge. This gives polynomial closure and attack tests.

All relevant contraries are literals. Every consistent closed attacker thus contains a closed attacker obtained by closing either the empty set or one of its members by Lemma~\ref{lem:unary}. Checking the consistent closures of these at most $1+2|C|$ choices suffices, since counterattacks against subsets persist. This use of single premises is related to the attack tests for bipolar rule systems in \cite[Lemma 3.5 and Proposition 3.6]{bip}. The closure and consistency requirements here follow from the clausal theory.

An admissible attacker of an ideal set would extend to a preferred set containing its target, contradicting conflict-freedom. For the converse assume the right side of \eqref{eq:krom} and take $P\in\Pref_C$. There is no attack from $P$ to $\Delta$. An attack in the reverse direction would force one by defense of $P$. If $P\cup\Delta$ were inconsistent, Lemma~\ref{lem:unary} would give an inconsistent pair $l\in P,m\in\Delta$. Then $P$ entails $\neg m$ and contains the opposite sign to $m$ by closure. The side containing the negative sign attacks the side containing the positive one, a contradiction.

Every sign forced by the union follows from one constituent, so the union is closed. Likewise any self-attack would give a self-attack of a constituent or a cross attack. Defense follows separately from the two sets. Thus $P\cup\Delta$ is admissible and equals $P$ by maximality. Apply Theorem~\ref{th:bij}.
\end{proof}

\begin{theorem}\label{th:krom}
Verification in the atomic belief Krom fragment is $\coNP$-complete. Hardness holds for consistent $T$ and an always admissible positive singleton.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:krom} gives the upper bound by guessing an admissible attacker after the initial tests. For the lower bound reduce from unsatisfiability of a 3-CNF $F$. Use a fresh ordinary atom $a$, one $c$ per clause and one $q_l$ for each literal $l$ of each variable. Write $\bar l$ for the complementary literal. Put in $T$ the binary clauses expressing
\begin{align*}
 Ba&\to a,\\
 \neg Bc&\to c,\qquad \neg Bc\to a &&\text{for each clause},\\
 \neg Bq_l&\to q_{\bar l} &&\text{for each literal},\\
 \neg Bq_l&\to c &&\text{for each occurrence of $l$ in clause $c$}.
\end{align*}
The query is $\{Ba\}$. Every $S\subseteq\As_C$ without an opposite pair is consistent and closed on $C$, since all ordinary atoms may be true while the unassigned modal atoms vary freely. Its ordinary atomic consequences are precisely the heads of implications whose antecedents were selected. Indeed one can set unspecified $Ba$ false and unspecified $Bq_l,Bc$ true, then set exactly the required heads true.

The query is admissible. An attacker must contain $\neg Ba$, countered by $a$. Suppose an admissible attacker exists. It contains $\neg Ba$ and must defend against each closed $\{\neg Bc\}$, even though this singleton attacks itself. It must therefore entail every $c$. It cannot contain $\neg Bc$ by conflict-freedom, so for each clause it selects $\neg Bq_l$ for some literal in that clause. It cannot select complementary literals, since the sign for one attacks the sign for the other. These choices extend to a satisfying assignment.

Conversely, from a satisfying assignment select $\neg Ba$ and $\neg Bq_l$ for every true literal. This is closed and conflict-free. An attack on $\neg Ba$ requires $Ba$ or some $\neg Bc$, countered through $\neg Ba$ or $c$. An attack on a selected $\neg Bq_l$ requires $\neg Bq_{\bar l}$, countered through $q_{\bar l}$. Hence the set is an admissible attacker. By \eqref{eq:krom} the query is ideal precisely for unsatisfiable $F$.
\end{proof}

\section{Consequence and counting}\label{sec:conseq}
\subsection{Reasoning from some ideal set}
In the sentence formulation of \cite[Table 6]{dunne} define
\[
 (T,\theta)\in\CA\quad\Longleftrightarrow\quad
            \exists S\in\Ideal(T)\quad S\ent\theta.
\]
For the upper bound, we represent the intersection of all preferred restrictions by a family of polynomial size.

\begin{theorem}\label{th:ca}
$\CA$ is $\Piv$-complete. Hardness holds for the theories $T_\Psi$ of Section~\ref{sec:encode} and the sentence $p$.
\end{theorem}
\begin{proof}
Reject an inconsistent $T$, which has no admissible set. Otherwise use $C=\Mod(T\cup\{\theta\})$. By Lemma~\ref{lem:ind} and Theorem~\ref{th:bij}, a positive answer means some $S\in\Adm_C$ entailing $\theta$ is included in the intersection of $\Pref_C$. For each sign absent from that intersection select a preferred set omitting it. The selected family of size at most $2|C|$ has exactly the same intersection. The intersection of an empty family is $\As_C$.

A negative certificate therefore consists of at most $2|C|$ preferred restrictions $P_i$ such that
\[
            \nexists S\subseteq\bigcap_i P_i
            \quad(S\in\Adm_C\ \land\ S\ent\theta).
\]
Any such family suffices because every ideal restriction lies in its intersection. This also covers absence of preferred sets, in which case no admissible set exists. Checking all $P_i$ is in $\Piii$ by the proof of Proposition~\ref{prop:upper}. The displayed condition is also in $\Piii$, as a violating $S$ can be guessed and tested in $\Sigma^{\mathrm p}_3$. Guessing the family gives a $\Sigma^{\mathrm p}_4$ test for nonmembership.

On $T_\Psi$, any ideal set entailing $p$ contains it by closure, so all preferred extensions contain $p$. Conversely if all contain $p$, the singleton itself is an ideal witness by Lemma~\ref{lem:query}. Theorem~\ref{th:main} gives hardness.
\end{proof}

\subsection{Counting preferred extensions}
Let $N(T,l)$ count full preferred extensions omitting an assumption $l$, and $M(T)$ count all full preferred extensions. Theorem~\ref{th:bij} makes both numbers finite. Creignou et al.~\cite[Theorem 5.1]{stable} count stable expansions. The functions $N$ and $M$ count maximal admissible sets over the full language.

Write $\cnt$ for functions counting strings of a specified polynomial length satisfying a $\Piii$ predicate. A parsimonious reduction preserves the count exactly. A metric reduction also permits polynomial-time postprocessing of the input and one output count.

\begin{theorem}\label{th:count}
$N$ is $\cnt$-complete under parsimonious reductions, and $M$ is $\cnt$-complete under metric reductions. Both lower bounds hold on the consistent theories of Section~\ref{sec:encode}.
\end{theorem}
\begin{proof}
Use the modal vocabulary of the input, including $l$ when applicable. Encode each restriction in a fixed order with two bits per modal atom, using $00,01,10$ for absent, positive and negative and rejecting $11$. Require any padding bits to be zero. Testing preferredness and omission is in $\Piii$. By Theorem~\ref{th:bij} exactly one string is counted per required full extension. Inconsistent theories give zero.

Theorem~\ref{th:class} and the same bijection give
\begin{equation}\label{eq:counts}
 N(T_\Psi,p)=|\{\xi:\Bad(\xi)\}|,\qquad
 M(T_\Psi)=2^{|X|+|Y|}+N(T_\Psi,p).
\end{equation}
For an arbitrary function in the class let its predicate on input $t$ and counted string $\xi$ be
\[
        \forall Y\,\exists Z\,\forall R\ P(t,\xi,Y,Z,R)
\]
with polynomial-time $P$. Apply the circuit construction of Section~\ref{sec:encode} to $\neg P$, obtaining $\Phi$ such that $\exists G\,\Phi(t,\xi,Y,Z,R,G)$ is equivalent to $\neg P$ for each fixed assignment, with $G$ the gate bits. Fix $t$ in the circuit and use $W=(R,G)$. Then
\[
 \Bad(\xi)\ \Longleftrightarrow\ 
 \forall Y\,\exists Z\,\forall W\ \neg\Phi(t,\xi,Y,Z,W)
 \ \Longleftrightarrow\ \forall Y\,\exists Z\,\forall R\ P(t,\xi,Y,Z,R).
\]
Only $\xi$ is counted. The first identity in \eqref{eq:counts} proves parsimonious hardness and the second permits subtraction of a known number with polynomial bit length.
\end{proof}

\section{Conclusion}
The verification problem asks whether a given set is admissible and lies in every preferred extension. Testing maximality among ideal sets would add a separate condition. For atomic beliefs and binary clauses, each relevant attack follows from at most one assumption. Ternary clauses can force a new assumption from a pair. Unless the polynomial hierarchy collapses, the binary fragment is therefore not $\Piv$-hard.

In the reduction, defending $\neg b$ after choosing $p$ and $d$ implements the $\forall Z\,\exists W$ test. By maximality, each refuting outer assignment leaves exactly one preferred extension omitting $p$. This correspondence gives both the decision lower bound and the counting identity~\eqref{eq:counts}.
\section*{AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper. The authors revised and formalized the proof.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}